\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{color}
\usepackage{fancyvrb}

\DefineVerbatimEnvironment{Highlighting}{Verbatim}{commandchars=\\\{\}}
\newenvironment{Shaded}{}{}

\newcommand{\AttributeTok}[1]{\textcolor[rgb]{0.49,0.56,0.16}{#1}}

\newcommand{\DataTypeTok}[1]{\textcolor[rgb]{0.56,0.13,0.00}{#1}}

\newcommand{\ExtensionTok}[1]{#1}

\newcommand{\FunctionTok}[1]{\textcolor[rgb]{0.02,0.16,0.49}{#1}}

\newcommand{\KeywordTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{\textbf{#1}}}
\newcommand{\NormalTok}[1]{#1}
\newcommand{\OperatorTok}[1]{\textcolor[rgb]{0.40,0.40,0.40}{#1}}

\newcommand{\StringTok}[1]{\textcolor[rgb]{0.25,0.44,0.63}{#1}}

\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={Recognizing Triangle-Free Geometric 3-Configurations},
  pdfauthor={Chia Chuan Hsu},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Recognizing Triangle-Free Geometric 3-Configurations}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Composing cycle motions removes the girth-twelve cut
exception}
\author{Chia Chuan Hsu}
\date{5 December 2026 (version 2)}

\begin{document}
\maketitle

\subsection{Abstract}\label{abstract}

Faithful real point-line realization of a connected simple cubic
bipartite graph of girth at least eight is in \(\mathrm{RP}\). Every
yes-instance has a drawing over a real number field of degree at most
two. In particular the algorithm covers girth twelve with minimum cyclic
edge cut six. Within the same girth range, every realizable input of
cyclic edge connectivity at least five admits a faithful realization
with independent incidence gradients. The new argument uses the cycle
space at a stressed drawing. If the return map is the identity along
every basis cycle at every faithful drawing, composing the cycle motions
fills an open set of the realization space with one incidence omitted.
The omitted incidence would then be a polynomial identity. A determinant
sign change gives an exterior where that identity fails.

Schaefer, Cardinal and Miltzow list the unrestricted cubic recognition
problem as CG-Open15. The girth-at-least-eight restriction is the
triangle-free case in configuration terminology. Boben, Grünbaum,
Pisanski and Žitnik studied geometric realizability of the small
triangle-free types. Alazemi and Betten enumerated further abstract
types. The present result is a uniform algorithm for recognizing
faithful real realizability in this restricted class. The existence of a
drawing for every input in the class is a separate question.
\href{https://arxiv.org/pdf/2407.18006\#page=88}{CG-Open15} ·
\href{https://doi.org/10.1007/s00454-005-1224-9}{Small triangle-free
configurations} · \href{https://doi.org/10.3390/math13243938}{Abstract
enumeration}

\subsection{1. Setup and existing sign
test}\label{setup-and-existing-sign-test}

The graph has one part for point rays and one for line normals in the
real projective plane. All rays within either part are distinct.
Incidence is precisely the listed edges. Over any infinite coordinate
field, choose a line avoiding all the named points and send it to
infinity by a projectivity over that field. All the named points and
lines then give an affine realization.

Write \(N\) for the total number of graph vertices and \(m\) for the
number of edges. Let \(\lambda_c\) be the minimum size of an edge cut
whose two induced sides each contain a cycle, with \(\lambda_c=+\infty\)
when there is no such cut. Here a simple graph is cubic if every vertex
has degree exactly three. The input contains the two parts or they can
be computed.

\textbf{Main Theorem (Triangle-free recognition).} On connected simple
cubic bipartite graphs of girth at least eight, faithful real
point--line realizability belongs to \(\mathrm{RP}\). Every yes-instance
has a faithful realization over a real number field of degree at most
two over \(\mathbb Q\). For inputs in the same girth class with
\(\lambda_c\ge5\), every yes-instance has a faithful realization at
which the full incidence Jacobian has independent rows. If
\(\lambda_c\le4\), the field can be taken to be \(\mathbb Q\).

Section 4 establishes the independent-gradient conclusion and the
quadratic field bound for \(\lambda_c\ge5\). Section 5 proves the
bit-model decision bound. The small-cut branch and the sign-region lemma
are proved in Appendices B and A, respectively.

The sign test uses an isometric cycle basis. A minimum-length binary
cycle basis is computable in polynomial time and is isometric, since any
strict shortcut splits a nonisometric basis cycle into two shorter
cycles whose sum is the old one. The same oriented cycles form a real
circulation basis. A binary nonzero minor of their cycle incidence
matrix remains nonzero over the reals.
\href{https://doi.org/10.1137/0216026}{Horton's cycle basis}

For an isometric cycle, fix its exterior and follow the cycle by joins
and meets from a freely chosen direction on the first carrier. This
gives a return matrix \(M\) on a projective line. The last incidence is
equivalent to the initial direction being fixed. The equation is binary
quadratic, and is identically zero when \(M\) is scalar. For
\(g\ge8,\lambda_c\ge5\), Appendix A proves that for each isometric cycle
there is a faithful exterior after adding a single specified contact
between one adjacent carrier and center, and that this contact crosses
zero transversely among drawings of the unaugmented exterior. All other
determinant factors remain nonzero. Thus the space of free exterior
parameters contains a real open region with \(\det M<0\) and two
distinct real fixed directions.

The algebraic test reduces the product of faithfulness guards modulo the
fixed-direction quadratic in a finite collection of charts. A nonzero
coefficient of its linear remainder can be certified by polynomial
identity testing. The nonzero set meets the open two-root region. The
remainder is then nonzero at at least one of its two real roots.
Conversely a faithful drawing with a nonscalar return, even a repeated
fixed root, gives a nonzero remainder by evaluation at that root. A
simple fixed root yields a stress-free drawing by the cycle-transport
argument of the sign test.

\subsubsection{Self-stress, cycle products and return
derivatives}\label{self-stress-cycle-products-and-return-derivatives}

At a faithful drawing, give each point and line a local two-dimensional
projective chart. For each incidence \(e=pL\) let \(h_e=L\cdot p\) in
the normalized representatives and let \(D_{v,e}=d_vh_e\) be its row on
the coordinates of its endpoint \(v\). The incidence Jacobian \(J\) has
one row per edge and one two-column block per vertex. A self-stress is
an edge vector \(\sigma\) with \(J^{\mathsf T}\sigma=0\), equivalently
\(\sum_{e\ni v}\sigma_eD_{v,e}=0\) at each vertex. This is the
projective rigidity matrix of Berman and collaborators in local
coordinates. \href{https://arxiv.org/abs/2407.17836}{Projective
rigidity}

Any two incident rows at \(v\) are independent. The two incident objects
give distinct linear forms vanishing on the same representative of
\(v\). Restriction of these forms to a complementary velocity plane is
an isomorphism. This applies to points and, by duality, to lines. Order
the three incident rows as \(D_1,D_2,D_3\) and choose their local
dependence \[c_v=(\det(D_2,D_3),\det(D_3,D_1),\det(D_1,D_2)).\] The
signed-minor identity gives \(\sum_{e\ni v}c_{v,e}D_{v,e}=0\). All three
coefficients are nonzero and the space of such dependencies is
one-dimensional.

Thus an equilibrium at every vertex has the form \(\sigma_e=s_vc_{v,e}\)
for \(e\ni v\). Agreement across an edge \(e=uv\) is precisely
\[s_v=r_{u\to v}s_u,\qquad
r_{u\to v}=c_{u,e}/c_{v,e},\qquad
r_{v\to u}=r_{u\to v}^{-1}.\] Connectedness implies that one nonzero
multiplier determines all others and that a nonzero stress has full
support. Fix one root multiplier to \(1\) and propagate on a spanning
tree. A nontree edge agrees with these values exactly when the product
of the directed ratios around its fundamental cycle is \(1\). A nonzero
stress therefore exists exactly when the cycle products are \(1\), and
in that case the stress space has dimension one. Rescaling any \(c_v\)
multiplies the ratios by factors that cancel around a cycle.
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/STRESS.md}{Spanning-tree
replay}

The same test works with the isometric binary cycle basis used by the
algorithm. Orient the edges once and let \(r_e\) be the ratio in that
orientation. For an oriented cycle \(C\), let \(\chi_C(e)\in\{0,1,-1\}\)
be its signed edge vector. Set \(\nu_e=1\) for \(r_e<0\) and \(0\)
otherwise, and \(\ell_e=\log|r_e|\). The sign of the cycle product is
determined by \(\langle\chi_C\bmod 2,\nu\rangle\) over \(\mathbb F_2\),
and its log absolute value is \(\langle\chi_C,\ell\rangle\) over
\(\mathbb R\). The basis detects both conditions. Its binary vectors
span the binary cycle space. The corresponding integer signed vectors
have an odd maximal minor, so they are independent over \(\mathbb R\),
and they span the real circulation space by its dimension \(m-N+1\). If
every basis product is \(1\), both tests vanish on every cycle. The
logarithms are used only to prove the equivalence.

Now fix the exterior of a basis cycle at a faithful drawing. At each
cycle vertex \(v\), choose a nonzero direction \(u_v\) in the
one-dimensional kernel of the attachment row. Write its infinitesimal
motion as \(z_vu_v\) and set \(a_{v,e}=D_{v,e}u_v\) for the two cycle
edges. Both values are nonzero by pairwise independence. The derivative
of the lift across an edge \(e=vw\) of the oriented cycle is the
transport \(z_w=-a_{v,e}z_v/a_{w,e}\). If \(e_{\mathrm{in}}\) and
\(e_{\mathrm{out}}\) denote the cycle edges entering and leaving \(v\),
the local dependence evaluated on \(u_v\) gives
\[c_{v,e_{\mathrm{in}}}a_{v,e_{\mathrm{in}}}
+c_{v,e_{\mathrm{out}}}a_{v,e_{\mathrm{out}}}=0.\] Multiplying the
transports and reindexing the denominator by the vertices of the cycle
gives the derivative of the return at the drawing's fixed ray.
\[\prod_{v\in C}\frac{-a_{v,e_{\mathrm{out}}}}{a_{v,e_{\mathrm{in}}}}
=\prod_{v\in C}\frac{c_{v,e_{\mathrm{in}}}}{c_{v,e_{\mathrm{out}}}}
=\left(\prod_{v\to w\in C}r_{v\to w}\right)^{-1}.\] In a projective
coordinate with the fixed ray at \(t=0\), the return is
\(t\mapsto \delta t/(\alpha+\beta t)\), where \(\alpha\delta\ne0\). The
fixed equation is \(t(\delta-\alpha-\beta t)=0\). The root is simple
exactly when the derivative \(\delta/\alpha\) differs from \(1\).
Consequently a faithful drawing has independent incidence gradients
exactly when some tested basis cycle has a simple fixed ray. A nonscalar
return can still have a repeated root. Its role in the sign test is to
certify nonidentity of the guard remainder, which guarantees a
simple-root drawing at some exterior in the two-root region.

\subsection{2. Circulations at a stressed
drawing}\label{circulations-at-a-stressed-drawing}

\textbf{Lemma 1.} At a faithful stressed drawing of a connected cubic
bipartite graph, the kernel of the full incidence Jacobian is isomorphic
to the real circulation space of the graph. If a chordless cycle has an
invertible lift and a scalar return at this drawing, the exact curve
moving the cycle and fixing its exterior has a nonzero tangent which
corresponds to a circulation supported on that cycle.

For an edge \(e=pL\) define the local function \(h_e=L\cdot p\) in
smoothly normalized homogeneous representatives. The two local incidence
gradients act on the two-dimensional velocities at \(p\) and \(L\). A
nonzero stress \(\sigma_e\) has no zero coordinates and is unique up to
scale, by propagation of the one local dependency. For a tangent vector
\(\dot x\), orient edges from points to lines and set

\[\phi_e
=\sigma_e\, d_p h_e(\dot p)
=-\sigma_e\, d_L h_e(\dot L).\]

The two expressions agree on the incidence tangent. At each vertex the
sum of the incident signed fluxes is zero by the local stress equation.
If the entire flux is zero, independence of two incidence gradients at
every vertex makes every velocity zero. The map to circulations is
therefore injective. The dimensions agree:

\[2N-(m-1)=m-N+1\]

by \(m=3N/2\) and the one-dimensional stress space. This calculation
concerns the linearized incidence equations.

For a scalar return, vary the initial point along its carrier and follow
the cycle, holding its exterior fixed. The return stays valid for every
sufficiently small variation and all strict guards stay valid. The
motion is nonzero on the starting point. The resulting nonzero flux is
zero on all edges outside the cycle. At each attachment edge one vertex
is fixed and the moving vertex preserves that edge, so its flux is also
zero. A circulation supported on a simple cycle is a multiple of its
oriented cycle vector. This proves the lemma.

\subsection{3. Composing the cycle
motions}\label{composing-the-cycle-motions}

\textbf{Lemma 2.} Fix an isometric cycle basis of a connected cubic
bipartite graph with no four-cycle. Suppose a faithful stressed drawing
exists and, at every faithful drawing, the return for each basis cycle
is scalar. For any edge \(e\), its incidence polynomial in the peeling
parameterization of \(G-e\) then vanishes identically.

Fix the starting drawing \(x_0\). Delete the equation for one edge
\(e\). The remaining incidence gradients are independent at \(x_0\),
since any nonzero row relation in the full system has all coefficients
nonzero. The relaxed incidences define a smooth local manifold
\(\mathcal M\) of dimension \(d=m-N+1\) by the implicit function
theorem. Its tangent at \(x_0\) also equals the tangent to all the
incidence equations.

For each basis cycle \(C_i\), define a local operation \(\Phi_i(x,t)\)
that varies its first point by an amount \(t\) along its existing
carrier, and reconstructs all vertices of \(C_i\) by the join-and-meet
formula. All coordinates outside \(C_i\) are retained. These operations
are jointly smooth near \((x_0,0)\). Choose a smooth local basis
\(b_0,b_1\) on the first carrier and a finite coordinate \(s\) for the
initial point, represented by \(b_0+s b_1\). Extend the coordinate \(s\)
to a ratio of two smooth linear coordinate forms with nonzero
denominator near the starting point. This also specifies \(s\) when the
point is perturbed off the carrier. Use \(b_0+(s+t)b_1\) and normalize
each cross product on a coordinate that is nonzero at the starting
drawing. This defines the operation smoothly on an ambient
neighbourhood.

On a faithful input these operations act as the identity at \(t=0\). By
the hypothesis of scalar returns, applying each operation with small
\(t\) gives another faithful drawing. Starting at \(x_0\), compose all
\(d\) operations, with independent real parameters in a sufficiently
small open neighbourhood of zero. At zero, the partial derivative in the
\(i\)-th parameter is the tangent of the \(i\)-th cycle motion. Indeed
the subsequent zero-parameter operations are the identity along that
faithful curve. By Lemma 1 these \(d\) derivatives are independent. In
local coordinates on \(\mathcal M\), the inverse function theorem now
gives an open neighbourhood of \(x_0\) in \(\mathcal M\) consisting of
faithful full drawings.

The graph \(G-e\) is two-degenerate. Every component has some degree
below three and the ordinary peeling uses at most two earlier
neighbours. In reverse peeling the choice at a free vertex is a
homogeneous triple. At one earlier neighbour use its cross product with
a free triple. At two earlier neighbours use their cross product. This
gives a single polynomial parameterization that attains every drawing
satisfying the retained edges whose rays are distinct within each type,
up to scaling. Coverage includes \(x_0\) because satisfying the omitted
edge causes no obstruction to any join or meet in \(G-e\).

Choose a preimage of \(x_0\) in the full real space of free peeling
parameters. Nearby parameters keep all representatives nonzero and map
continuously into the local \(\mathcal M\) in the fixed projective
charts. Therefore the preimage of the open neighbourhood in
\(\mathcal M\) is open in the free parameter space and contains the
chosen preimage. The polynomial for the deleted incidence vanishes on
that nonempty open set, so it is identically zero. This proves Lemma 2.
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/NOTES.md}{Peeling
construction}

\subsection{4. The sign test contradicts the
identity}\label{the-sign-test-contradicts-the-identity}

Assume \(g\geq8\), \(\lambda_c\geq5\), and a faithful real drawing
exists. Suppose every such drawing has a stress. By Section 1, any
faithful nonscalar return on a basis cycle would already give a
simple-root drawing and hence a stress-free one. All faithful drawings
must therefore have scalar returns on every basis cycle, as required by
Lemma 2.

Choose one basis cycle and omit its last edge \(e\). Use free peeling
parameters \(z\) for its exterior. Choose a carrier pivot \(j\) valid at
a faithful drawing of the full graph. For the other two coordinate
indices \(k,\ell\), use the polynomial basis \(A_{0,j}e_k-A_{0,k}e_j\)
and \(A_{0,j}e_\ell-A_{0,\ell}e_j\), where \(e_k,e_\ell,e_j\) are
standard coordinate vectors. When \(A_{0,j}\ne0\), two homogeneous
parameters on this basis give the initial direction. Lift by the
prescribed joins and meets and stop before closing the last edge. Let
\(C\) be the polynomial evaluation of the last line on the first point.

Let \(Q\) be the polynomial product of the pivot, the nonzero-ray and
within-part distinctness guards, and the nonincidence guards for all
nonedges of \(G\). These guards leave \(e\) unconstrained. Exterior
peeling covers the chosen faithful drawing up to scale, so \(Q\) is
nonzero at a preimage of that drawing.

The sign-switch construction gives a nonempty open set \(U\) of free
exterior parameters with \(\det M<0\). The pivot polynomial is nonzero
because it is nonzero at the faithful witness. Its zero set cannot
contain \(U\). At any \(z\in U\) with the pivot nonzero, the return is
nonscalar and invertible. An initial direction other than its two fixed
directions has \(C\ne0\). Thus \(C\) is a nonzero polynomial. The
product \(QC\) is nonzero and has a nonzero evaluation in
\(U\times\mathbb R^2\). This gives a drawing of \(G-e\) satisfying every
retained incidence and all the guards, with \(e\) absent. It is also
attained by the peeling parameterization of \(G-e\), contradicting the
identity of Lemma 2.

We conclude that every faithful real yes-instance with \(g\geq8\) and
\(\lambda_c\geq5\) has a stress-free drawing. Some basis cycle at such a
drawing has a simple fixed ray. A simple root and all strict guards
persist near the witnessing exterior. Choose rational peeling parameters
in that neighbourhood and take the corresponding root of the rational
fixed quadratic. All joins and meets stay in that root's real field of
degree at most two. This is a field-degree bound. The bit length of the
coordinates can depend on the choice of the rational exterior.

\subsection{5. The recognition algorithm and its bit
complexity}\label{the-recognition-algorithm-and-its-bit-complexity}

\subsubsection{Selecting the polynomial
circuits}\label{selecting-the-polynomial-circuits}

Take a connected simple cubic bipartite graph of girth at least eight.
These input conditions can be checked in polynomial time. Enumerate
subsets of at most four edges in increasing size. Look for a deletion
leaving at least two components that contain a cycle. Such a deletion
gives a cyclic cut of no larger size by taking one cyclic component
against the rest of the graph. Conversely, deleting the boundary of a
cyclic cut separates two cyclic components. The enumeration uses
\(O(m^4(N+m))\) adjacency-list operations and finds a minimum cyclic cut
if its size is at most four.

If such a cut is found, use the small-cut charts. For a two-edge cut the
recognition condition is the conjunction of the two piece guards, tested
by their product on separate peeling parameters. For three edges at
least one of the port-chart polynomials is nonzero exactly when the
pieces can be glued faithfully. The collinear shortcut in that proof is
sound because whenever the two pieces are realizable and the three
source ports can be made noncollinear, the noncollinear gluing already
gives a valid drawing. For four edges the off-carrier and named-carrier
charts solve one or two linear equations, using finitely many pivot
choices, and impose all remaining strict guards. These reductions also
give rational drawings for their yes-instances.
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/NOTES.md\#2-exact-gluing-cubic-completion-and-two-edge-cuts}{Two-
and three-edge charts} ·
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/FOUR-CUT.md}{Four-edge
charts}

If there is no such cut, compute a minimum-length cycle basis, using
unit edge weights in Horton's polynomial-time algorithm. The
shortest-path lengths have \(O(\log N)\) bits and basis independence is
tested over \(\mathbb F_2\). The circuit construction uses each of the
\(d=m-N+1\) basis cycles. For one cycle, reverse peeling assigns its
exterior vectors by free triples and cross products. This uses \(O(N)\)
arithmetic gates with reuse of the earlier vectors. For each of three
choices of a carrier pivot, use a polynomial carrier basis as in Section
4. Its two basis rays and the ray of their sum give three choices of
infinity. A nonscalar return has at most two fixed rays, so at least one
of the choices makes the fixed equation a quadratic with nonzero leading
coefficient in a finite coordinate \(t\).

On a chart, the lifted vectors on the cycle are linear in \(t\),
including the last line before closure. The fixed equation is the
evaluation of that last line on the initial point, a quadratic
\(q(t)=At^2+Bt+C\). At a nondegenerate exterior it has the same
projective roots as the return equation. The open guards test nonzero
representatives, distinct points, distinct lines and the absence of
every forbidden incidence. There are \(O(N^2)\) guards. Replacing a
vector guard by its squared norm produces a polynomial \(g_i(t)\) of
degree at most four. A dot-product nonincidence can be used directly.

Starting from \(R=1\), multiply \(R\) by \(g_i\) and reduce it to degree
at most one for each guard. With \(P=R g_i\) of degree at most five, for
\(j=5,4,3,2\) replace \(P\) by \(A P-[t^j]P\,t^{j-2}q\). The
degree-\(j\) term cancels and the value at any root of \(q\) is
multiplied by \(A\). The final \(R\) is therefore the ordinary remainder
up to a power of \(A\), where \(A\ne0\). Each step uses a constant
number of coefficient gates and no division. Multiply each of its two
coefficients by the pivot, the leading coefficient, and any strictly
required exterior or chart denominator factors. These two integer
polynomials are the tests for the chart. A rational chart in the
small-cut branch can be treated by propagating numerator-denominator
pairs and imposing the nonzero denominator guards from that chart.

Each cycle uses at most nine charts and two output polynomials per
chart. The \(O(N^2)\) coefficient gates per chart give \(O(N^3)\) gates
in the connected high-connectivity branch. The small-cut branch has
polynomial-size circuits as well. All constructions use integer
constants of polynomial bit length. Let the tested polynomials be
\(T_1,\ldots,T_h\) and use the single integer circuit
\[F=\sum_{i=1}^h T_i^2.\] Variable lists can be padded to place all
tests in one polynomial ring. Since their coefficients are real, the
identity \(F=0\) holds exactly when every \(T_i\) is identically zero.

\subsubsection{Correctness of the
reduction}\label{correctness-of-the-reduction}

For the small-cut branch, the gluing results give \(F\ne0\) exactly for
realizable inputs. For the high-connectivity branch, a nonzero \(T_i\)
on a fixed chart has a nonzero evaluation on the real open two-root
region of its cycle. The included factors make the chart valid there. A
linear remainder cannot vanish at both distinct real roots, so a passing
root gives a faithful drawing. Conversely, a faithful drawing implies
the existence of a stress-free one by Section 4. Some basis cycle then
has a simple fixed ray. At its faithful exterior and a chart with a
finite quadratic, the guard product is nonzero at that root. Hence the
remainder has a nonzero coefficient and \(F\ne0\). Thus the integer
identity test decides real realizability. It does not need to compute
the coordinates of a witness.

\subsubsection{One-sided modular
testing}\label{one-sided-modular-testing}

Let \(s\geq2\) bound the gate count, the number of input variables and
the bit length of the integer constants of the circuit for \(F\). Such
an \(s\) is polynomial in the graph input size. At each gate the total
degree at most doubles the preceding maximum, starting at at most one,
so \(\deg F\leq2^s\). For an intermediate integer polynomial \(f\), put
\(L(f)=\log_2\max(2,\lVert f\rVert_1)\), where the norm is the sum of
absolute coefficient values. Under addition or subtraction, \(L\)
increases to at most \(1+\max(L(f),L(g))\), and under multiplication to
at most \(L(f)+L(g)\). Consequently
\[\log_2 |a|\leq L(F)\leq(s+1)2^s\leq 2^{2s}\] for every nonzero
coefficient \(a\) of \(F\).

Set \(D=2^{8s}\). One trial uses a uniform modulus
\(M\in\{D,\ldots,2D-1\}\) and, independently, sets each input variable
to a uniform integer in \(\{0,\ldots,D-1\}\). Evaluate the division-free
circuit modulo \(M\). Accept if the result is nonzero. An identically
zero integer polynomial evaluates to zero in every residue ring,
including for composite \(M\).

Suppose \(F\ne0\), and fix one nonzero coefficient \(a\). There are at
most \(2^{2s}/\log_2 D\) primes in this interval that divide \(a\). The
product of distinct such primes divides \(|a|\), and each prime
contributes at least \(\log_2 D\) to its bit logarithm. The interval
contains at least \(D/(2\log_2 D)\) primes, by Rosser and Schoenfeld's
bound \(\pi(2x)-\pi(x)>3x/(5\ln x)\) at \(x=D\). The endpoints are
composite. Since \(2^{2s}\leq D/4\), the probability of a prime modulus
preserving \(a\) is at least \(1/(4\log_2 D)\). For any such prime
\(p\), \(F\bmod p\) is a nonzero polynomial and its evaluation grid has
\(D\) distinct field elements in each coordinate. The Schwartz--Zippel
bound gives a conditional probability of a zero evaluation at most
\(2^s/D\leq 1/2\). In the induction proof, if the last variable has
degree \(j\), the leading coefficient has total degree at most
\(\deg F-j\) in the other variables. Its probability of vanishing is at
most \((\deg F-j)/D\), and otherwise the last variable makes the
evaluation zero with probability at most \(j/D\).
\href{https://denisevellachemla.eu/Rosser-Schoenfeld-1962.pdf\#page=6}{Rosser
and Schoenfeld, (3.8)} ·
\href{https://pages.cs.wisc.edu/~cs787-1/Schwartz1980.pdf}{Schwartz,
polynomial identity testing}

Each trial therefore accepts a yes-instance with probability at least
\(1/(8\log_2 D)=1/(64s)\). After \(128s\) independent trials, the
probability of rejecting a yes-instance is at most \(e^{-2}<1/3\). The
sampler uses exactly \(8s\) random bits for each modulus offset or
variable value. It uses the sampled modulus directly. The prime count is
only for proving the success probability. There are \(O(s)\) modular
gate operations per trial on \(O(s)\)-bit operands, using \(O(s^3)\) bit
operations per trial by schoolbook arithmetic. The repetitions use
\(O(s^4)\) arithmetic bit operations and \(O(s^3)\) random bits.
Together with polynomial graph preprocessing and circuit construction,
this is an \(\mathrm{RP}\) algorithm.

For a disconnected input in the same girth range, amplify the failure
probability on each of its \(k\) components to at most \(1/(3k)\) and
accept if all components pass. A union bound gives the same one-sided
error guarantee. Independently realized components can be placed
together by separate generic projectivities avoiding all cross
coincidences and incidences. The field-degree bound here is for a
connected input.

\subsection{6. Replays}\label{replays}

An exact circulation check uses the stressed rational Gray drawing. All
28 cycle-basis returns are scalar there. Using an independently
calculated exact stress, the replay shows that the 28 normalized cycle
velocities give circulations of rank 28, precisely the dimension of a
one-edge relaxation. Other previously checked exteriors of the same
abstract graph give simple directions. This illustrates the quantifier
in Lemma 2, which assumes scalar returns throughout the faithful locus.

The Pappus configuration shows that the girth hypothesis in the
stress-free assertion matters. Its Levi graph has girth six and minimum
cyclic cut six. Delete the incidence between the final Pappus
intersection and the line through the other two intersections. In a
neighbourhood of any faithful realization, the retained incidences still
construct the two triples on the source lines and the three distinct
intersections of the prescribed joins. Pappus's theorem makes the
intersections collinear and forces the omitted incidence. An independent
full incidence Jacobian would allow that incidence to vary while all the
retained ones stay fixed, by the submersion theorem. Thus every faithful
Pappus drawing has a self-stress. The replay verifies the minimum cut by
exhaustive edge deletion and checks stress dimension one at the
displayed rational drawing.
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/verify_open15.py}{Pappus
drawing and incidence list}

The replay also treats a concrete 244-vertex input at exactly girth
twelve and cyclic connectivity six. Start with two copies of Tutte's
126-vertex 12-cage, delete each copy's star at vertex zero, reverse the
polarity of the second copy, and match the six exposed vertices in index
order. Number each cage from 0 to 125. Besides the two cycle edges at
vertex \(i\), put in the edge from \(i\) to \(i+d_{i\bmod18}\) modulo
126, using the following LCF offsets. \textsubscript{}\textasciitilde{}
(17, 27, -13, -59, -35, 35, -11, 13, -53, 53, -27, 21, 57, 11, -21, -57,
59, -17). \textsubscript{}\textasciitilde{} The replay checks degree,
connectedness, girth and the exposed cut.
\href{https://www.maplesoft.com/support/help/view.aspx?path=GraphTheory\%2FSpecialGraphs\%2FLCFGraph}{Maple
LCF table} · \href{https://cage.ugent.be/~hvm/artikels/116.pdf}{Tutte
12-cage construction}

The minimum cyclic cut is six. The two pieces contain cycles and the
seam is a six-edge cut. To rule out a smaller one, use cyclic edge
connectivity twelve of the original edge-transitive cage. Both cyclic
sides of an at-most-five-edge partition cannot meet one deleted-star
piece in cyclic subgraphs. Otherwise putting the star wholly on one of
those sides extends the cut to the original cage with at most three new
crossings. At least one side meets each piece cyclically by edge count,
since each piece has 122 vertices and 180 internal edges. The opposite
piece portion is thus a forest.

The forest identity for a portion of size \(s\) with \(c\) components
and \(p\) original seam endpoints is
\(s+2c=|\partial_{\mathrm{piece}}|+p\). If the two cyclic portions lie
on the same side, the opposite side has at most \(5+12-4=13\) vertices,
unless one forest portion is empty and there is no seam cycle there. Two
distinct seam endpoints within a piece are at distance at least eight,
by combining any internal path with the star path of length at most four
in the original girth-twelve cage. Thus a seam cycle has at least 18
vertices, so the other side cannot be cyclic. If the two cyclic portions
lie on opposite sides, a tree in either wrong-side portion with
\(p\geq2\) seam endpoints has at least \(4p\) vertices. The radius-three
balls around its marked endpoints are disjoint and each contains at
least four tree vertices. Such a tree costs at least \(3p+2>5\) internal
crossings. Otherwise each wrong-side forest costs at least its number
\(p\) of seam endpoints, enough to pay for every crossing lost from the
six-edge seam. This excludes a smaller cyclic cut.
\href{https://dml.cz/handle/10338.dmlcz/132921}{Cage cyclic connectivity
via edge transitivity}

For the lexicographically first 12-cycle selected by the
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/verify_cycle_flex.py}{pinned
exact replay}, the first trial using seed 120506 gives nonzero linear
remainder coefficients \((197573,652406)\) modulo \(1000003\). All
denominators used in the specialization are invertible there. This is an
exact certificate of nonidentity for the tested guard remainder, and the
sign argument proves existence of a real faithful drawing for this
graph. The finite-field evaluation is evidence about the integer
polynomial. The sign-switch replay also includes a nonzero modular
remainder at a specialization whose real discriminant is negative. The
real existence argument for a nonzero test uses the separate two-root
region.
\href{https://github.com/easyvibecoding/math/blob/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15/cycle-sign-results.json}{Sign-switch
replay}

Lean 4 checks the signed-minor equilibrium and local proportionality,
propagation of nonzero support, and existence and uniqueness of
root-normalized multipliers under the closed-walk product condition. It
checks the product identity for the linearized cycle transport and the
nonzero-minor lift from \(\mathbb F_2\) to \(\mathbb R\). The flux
lemmas use zero weights and zero derivative rows on nonedges where they
index all point-line pairs. The inverse-function and
polynomial-vanishing lemmas take the stated chart and differentiability
conditions as hypotheses. The projective Jacobian construction, the
identification of the cycle transport with the geometric return
derivative, the sign-region construction and the end-to-end
\(\mathrm{RP}\) proof are written arguments. The exact replays use
Python 3.12 and 3.15 on macOS arm64.

OpenAI Codex assisted with proof development, formalization, replays,
and manuscript preparation. GPT-6.2 Astra independently reviewed the
written main argument.
\href{https://github.com/easyvibecoding/math/tree/c4e2e975ed7f5fb04cdf14f9c514241e4cf126eb/research/cg-open15}{Source,
companion proofs and replay files}

\begin{Shaded}
\begin{Highlighting}[]
\ExtensionTok{python3} \AttributeTok{{-}B}\NormalTok{ research/cg{-}open15/verify\_cycle\_flex.py }\DataTypeTok{\textbackslash{}}
  \KeywordTok{|} \FunctionTok{diff} \AttributeTok{{-}u}\NormalTok{ research/cg{-}open15/cycle{-}flex{-}results.json }\AttributeTok{{-}}
\ExtensionTok{lake}\NormalTok{ env lean }\AttributeTok{{-}DwarningAsError}\OperatorTok{=}\NormalTok{true research/cg{-}open15/CycleFlex.lean}
\ExtensionTok{pandoc} \AttributeTok{{-}f} \StringTok{\textquotesingle{}markdown+tex\_math\_single\_backslash\textquotesingle{}} \AttributeTok{{-}V}\NormalTok{ geometry:margin=1in }\DataTypeTok{\textbackslash{}}
\NormalTok{  research/cg{-}open15/CYCLE{-}FLEX.md }\AttributeTok{{-}o}\NormalTok{ research/cg{-}open15/cycle{-}flex.pdf}
\end{Highlighting}
\end{Shaded}

\subsection{Appendix A. A transverse extra incidence on the
exterior}\label{appendix-a.-a-transverse-extra-incidence-on-the-exterior}

\textbf{Lemma A.1 (One added incidence).} Let \(G\) be connected,
simple, cubic and bipartite with \(\lambda_c\ge5\). Let \(S\) be a
vertex subset whose complement contains a cycle. If \(H\) is \(G[S]\)
with at most one added edge of opposite types, and \(H\) is subcubic and
four-cycle-free, then \(H\) has a faithful rational drawing.

To see that \(H\) has a degree-two peeling order, a cubic component
would have zero boundary in \(G\) without the added edge, or boundary
two with it. Zero contradicts connectedness. In the second case the
component still contains a cycle after removal of the added edge: with
\(v\) vertices it has \(3v/2-1>v-1\) original edges. Together with the
cycle in the complement this contradicts \(\lambda_c\ge5\). Thus each
component has a degree deficit, and successively removing deficient
vertices peels it completely.

In reverse peeling, place a vertex \(u\) by free choice, a choice on a
pencil, or the join or meet of its two preceding neighbors. The first
two choices avoid finitely many excluded objects. In the last case the
constructed object cannot equal a preceding object of its own type, by
faithfulness of the prefix and the absence of four-cycles. It can gain
an unwanted incidence with a preceding opposite-type vertex \(v\).

The prescribed prefix equations have full row rank. A nonzero relation
of incidence rows would propagate through a connected component by the
two-row independence at each vertex from Section 1, and would hit a
degree deficit. It suffices to show that at any unwanted incidence
\(uv\), its derivative on the prefix tangent is nonzero. Otherwise there
would be a row dependence with a nonzero coefficient on \(uv\) after
adding that edge temporarily. Let \(W\) be the component of the prefix
minus \(v\) containing \(u\). Only \(v\) can exceed degree three in the
temporarily augmented graph. The same local independence propagates
nonzero coefficients throughout \(W\), so every vertex there has three
neighbors in \(W\cup\{v\}\). Simplicity and bipartiteness give at least
three vertices of each type in \(W\cup\{v\}\), hence \(|W|\ge5\).

Let \(b\le3\) count original \(G\)-edges from \(W\) to \(v\). Saturation
implies \(|\partial_G W|\le b+3\): inside the prefix only edges to \(v\)
leave \(W\), and outside it the only possible original missing slots are
the at most three extra edge ends in \(W\). Since a forest on \(|W|\)
vertices in a cubic graph has boundary at least \(|W|+2\ge7\), \(W\)
contains a cycle. If \(b\le1\), its boundary has size at most four. For
\(b\ge2\), adjoining \(v\) gives boundary at most
\((b+3)+(3-2b)=6-b\le4\). The other side still contains the cycle
outside \(S\). This contradicts \(\lambda_c\ge5\).

The implicit function theorem on the prefix equations now realizes a
tangent avoiding the finitely many unwanted incidences, since their
differentials are nonzero on that tangent space. Existing strict guards
persist. This proves faithful real existence inductively. The
homogeneous polynomial peeling chart covers the final faithful drawing,
and its guards are open, so a rational choice of chart parameters gives
a rational drawing.

\textbf{Lemma A.2 (Two-root region).} If also \(G\) has girth at least
eight, then for every isometric cycle \(C\) there is a nonempty open
region in the full exterior peeling parameter space with faithful
exterior and an invertible return of negative determinant.

Write the cycle as \((P_0,L_0,P_1,L_1,\ldots)\), with \(A_i\) the
exterior line of \(P_i\) and \(B_i\) the exterior point on \(L_i\).
Isometry and the girth assumption make these ports distinct and exclude
edges between ports. A repeated port gives a length-two outside path
between same-parity anchors, and an edge between ports gives a
length-three outside path between opposite-parity anchors. Isometry
supplies a shorter or equal internal path, forming a cycle of length at
most six. Add \(B_0\in A_0\). Its endpoints had exterior degree two, and
a four-cycle using the new edge would combine a length-three exterior
path with the length-three path through \(P_0,L_0\) in \(G\),
contradicting girth. Lemma A.1 gives a faithful augmented exterior. Its
incidence Jacobian has full row rank by propagation to a deficit. On
dropping the extra equation, its value therefore varies with nonzero
derivative along a smooth path on the other equations.

The step projecting a point \(u\) from \(A_i\) through \(B_i\) onto
\(A_{i+1}\) is \(F_i(u)=A_{i+1}\times(B_i\times u)\). For \(u,v\) on
\(A_i\), \[F_i(u)\times F_i(v)=
 (A_{i+1}\cdot B_i)\bigl(B_i\cdot (u\times v)\bigr)A_{i+1}.\]
Multiplying these area factors and using the same initial and final
basis gives \[\det M=\prod_i (A_i\cdot B_i)(A_{i+1}\cdot B_i).\]
Precisely the \(A_0\cdot B_0\) factor vanishes at the augmented
exterior. On one side of the transverse motion, \(\det M<0\) and all
faithfulness guards of the original exterior hold. This open set has a
nonempty open inverse image under the polynomial chart of the exterior.
Negative determinant gives positive fixed-direction discriminant and two
simple real directions in the projective line.

\subsection{Appendix B. The cyclic-cut
branch}\label{appendix-b.-the-cyclic-cut-branch}

\textbf{Theorem B.1 (Two to four edges).} For a connected simple cubic
bipartite graph with no four-cycle and \(\lambda_c\le4\), faithful real
recognizability reduces in polynomial time to nonidentity of integer
arithmetic circuits. Every real yes-instance has a faithful rational
drawing.

For a vertex side \(S\), the number of point-to-outside-line edges minus
the number of outside-point-to-line edges is \(3(|P\cap S|-|L\cap S|)\).
There is no bridge. All two-edge cuts are cyclic since a nonempty forest
side on \(v\) vertices leaves at least \(v+2\) edges. Choose a minimum
cyclic cut, with connected sides: without a two-edge cut every component
of a side has at least three outgoing edges. Each side has a degree
deficit and the polynomial peeling chart covers all its faithful
placements. In each construction below the chart product includes the
strict guards on both sides and in the combined drawing.

\textbf{Cut of size two.} There is one crossing of each polarity. The
point and line port cannot be incident on both sides, for this would
give a four-cycle. Move a side whose pair \((q,M)\) is nonincident,
keeping the other side with ports \((p,L)\) fixed. Choose the image
\(q'\) on \(L\) off all other old lines and points, and choose \(M'\)
through \(p\) avoiding all other old points, old lines and \(q'\). A
projectivity maps \((q,M)\) to \((q',M')\). The stabilizer acts by a
block change on \(M'\) and \(q'\). A nonfixed point ranges over \(M'\)
or the points off \(M'\) other than \(q'\); the line orbits are dual.
Since \(M'\) is not an old line and \(q'\) is not an old point, each
extra incidence or equality is a proper exclusion. Their finite union is
avoidable over the same infinite field by a nonzero-polynomial
specialization. Thus the cut is realizable exactly when both sides pass
their own peeling guard tests, with rational gluing for rational sides.

\textbf{Cut of size three.} All three crossings have one polarity, say
source points \(p_i\) on the moving side and lines \(L_i\) on the fixed
side. Without a two-edge cut there is no vertex separator of size at
most two. A cut vertex is impossible by cubicity and the absence of a
bridge. If two vertices separate the graph, each remaining component
needs at least three edges to them. There must be two components and the
two separator vertices are nonadjacent. Each component sends two edges
to one separator vertex and one to the other, because absence of a cut
vertex forces both attachments. Putting each separator vertex with its
two-edge component creates a two-edge cut. This proves the claim and
forces three distinct endpoints on each side of the size-three cut,
since a cyclic side still has vertices after deleting its repeated
boundary endpoints.

If a faithful moving side can have noncollinear \(p_i\), take pins
\(q_i\) on \(L_i\) avoiding the other fixed lines and points. They can
be chosen noncollinear with pairwise joins avoiding all fixed points.
Each condition excludes a proper polynomial zero set on the product of
three distinct carrier lines. Move the source triangle to the pins.
Under its diagonal stabilizer, nonpin points range on a triangle side or
an open plane orbit, and nonfixed lines range in a pencil through one
pin or an open dual orbit. The fixed joins of two pins were chosen to
avoid unwanted contacts. Thus all cross guards can be met. Use free
pencil parameters \(q_i=L_i\times w_i\), and an adjugate to send the
basis \((p_1,p_2,p_3)\) to \((q_1,q_2,q_3)\). This is a guarded
polynomial test for the noncollinear case.

For the collinear case choose a free target normal \(D\) for the carrier
and take \(q_i=L_i\times D\). A faithful full drawing with collinear
ports has \(D\ne L_i\) for each \(i\), since otherwise the other pins
acquire an unwanted contact. Use source and target frames
\((p_1,p_2,e_j)\) and \((q_1,q_2,e_k)\), choosing coordinate axes with
nonzero frame determinants. In these frames let \(\alpha,\beta\) and
\(c,d\) be the first two coordinates of \(p_3,q_3\), up to common
nonzero scales. Send the three source-frame vectors to
\(c\beta q_1,d\alpha q_2\), and a free triple. With nonzero coefficients
and determinants this places the three collinear pins as required and
captures every faithful collinear extension. Test all nine charts. If
the source collinearity determinant is identically zero in its peeling
parameters, these charts always impose the last incidence. If it is a
nonzero polynomial and both sides are realizable, it can hold nonzero
jointly with their guards, and the noncollinear construction guarantees
a yes-instance. This justifies taking the disjunction of all charts
without adding a zero-polynomial test inside the randomized algorithm.

\textbf{Cut of size four.} There are two crossings of each polarity.
Every side's port endpoints are distinct. Moving a vertex with two or
more crossing edges to the other side reduces the cut to at most three
and preserves a cycle on both sides, since it removes a vertex of
internal degree at most one from its old side. This contradicts
minimality. Write the contacts \(p_i\in L_i\), \(a_j\in M_j\) for
\(i,j=1,2\), with \(p_i,M_j\) on the moving side. As in a faithful
drawing the carrier \(S_0\) of \(p_1,p_2\) may equal one named \(M_j\),
use two chart types. If it equals neither, both \(a_j\) can be moved off
the image carrier while keeping the four incidences:

\begin{itemize}
\tightlist
\item
  Start with points \(e_1,e_2\) on \(z=0\), and fixed lines
  \(L_1=(0,1,m)\), \(L_2=(1,0,n)\). Perturb the first two projectivity
  columns to \(X=(1,-mz_1,z_1)\) and \(Y=(-nz_2,1+\delta,z_2)\), keeping
  the third \(V\) near \(e_3\). These enforce the two \(p_i\) contacts.
\item
  If just \(a_1=(1,t,0)\) lies on the carrier, then \(M_1=(t,-1,m_1)\),
  \(t\ne0\). The derivative of \(M_1\cdot T^{-1}a_1\) in \(\delta\) is
  \(t\), and its derivative in \(V\) vanishes. The off-carrier \(a_2\)
  gives a nonzero derivative in a coordinate of \(V\). Solve those two
  variables by the implicit function theorem. The derivative of
  \(a_1\cdot(X\times Y)\) is \(-(z_1+t z_2)\), so a displacement takes
  it off the carrier.
\item
  If both \(a_j=(1,t_j,0)\) lie there, the two different \(t_j\) are
  nonzero. Write \(M_j=(t_j,-1,m_j)\). Their derivative rows in
  \((z_1,z_2,\delta)\), divided by \(t_j\), are
  \((-(m+m_j)/t_j, nt_j-m_j,1)\). Equality of the rows means
  \(m_j=nt_j-m\) for both, or concurrence at \(L_1\cap L_2\). A small
  motion of the moving side fixing \(z=0\) pointwise moves this
  off-carrier intersection while preserving the four contacts. With
  independent rows the implicit function theorem gives a nonzero tangent
  with nonzero \((z_1,z_2)\) part. The two different functionals
  \(z_1+t_jz_2\) cannot both vanish there. The preceding case then takes
  a remaining point off the carrier. All motions preserve the strict
  guards.
\end{itemize}

For the rational charts, take a source basis \((p_1,p_2,e_k)\). In the
off-carrier case choose first target columns \(X\in L_1,Y\in L_2\) from
free pencils. If \(M_1\) is the source carrier, choose a line \(D\)
through \(a_1\) and choose \(X,Y\) by intersecting \(D\) with
\(L_1,L_2\), with independent nonzero scales. Faithfulness excludes
\(D=L_i\). The \(a_1\) contact then holds by construction. For each
remaining contact write the source normal in the frame as
\((m_{j1},m_{j2},m_{j3})\). With \(\Delta_j=a_j\cdot(X\times Y)\ne0\),
the third column \(V\) must satisfy \[\begin{aligned}
 C_j\cdot V+m_{j3}\Delta_j &=0,\\
 C_j\cdot V &=
 m_{j1}a_j\cdot(Y\times V)+m_{j2}a_j\cdot(V\times X).
 \end{aligned}\] Evaluating \(C_j\) on \(X,Y\) shows it is nonzero. Two
such rows are independent at a solution, since proportional rows
together with compatible constants would make the two source normals
proportional. Solve by Cramer's rule in one or two pivot coordinates of
\(V\), and include all nonzero determinants and the required guards. The
small motions just proved and the named-carrier case cover all real
yes-instances. Each valid chart gives a faithful full drawing.

For every size of cut there are polynomially many circuits of polynomial
size. One can enumerate subsets of at most four edges to find a minimum
cut. For a minimum cyclic cut both sides are connected, so the
components after deleting its edges give the partition to check. A
rational chart with nonzero guard product has a rational specialization,
and the two-edge gluing works over that field. Section 5's modular test
gives the stated bit bound.

\end{document}